\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=24mm,headheight=15pt]{geometry}
\usepackage{microtype,booktabs,tikz,fancyhdr,needspace}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Diligent Reducibility on Cantor Space},
 pdfauthor={Saman Farhat},
 pdfkeywords={Weihrauch reducibility, Cantor space, computably enumerable sets, degree structures}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\N}{\mathbb N}
\newcommand{\Ca}{2^{\N}}
\newcommand{\Tr}{2^{<\N}}
\newcommand{\eps}{\varepsilon}
\newcommand{\up}{\upharpoonright}
\newcommand{\dil}{\leq_{\mathrm{dil}}}
\newcommand{\sdil}{<_{\mathrm{dil}}}
\newcommand{\eqdil}{\equiv_{\mathrm{dil}}}
\newcommand{\bt}{\leq_{\mathrm{b}}}
\newcommand{\sbt}{<_{\mathrm{b}}}
\newcommand{\eqbt}{\equiv_{\mathrm{b}}}
\newcommand{\W}{\mathrm W}
\newcommand{\LPO}{\mathsf{LPO}}
\newcommand{\cl}{\mathcal C}
\newcommand{\bd}{\mathcal B}
\newcommand{\hit}{\operatorname{Hit}}
\newcommand{\dn}{\mathord{\downarrow}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\zeros}{0^\omega}
\newcommand{\sm}{\mathbin{\triangle}}
\newcommand{\md}{\equiv_{\mathrm M}}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begingroup\centering
    {\bfseries\LARGE\@title\par}\vspace{9pt}
    {\large\@author\par}
  \endgroup\vspace{5pt}}
\makeatother

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Diligent Reducibility on Cantor Space}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Diligent Reducibility on Cantor Space},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Diligent Reducibility on Cantor Space}{Saman Farhat}

\begin{abstract}
We construct Boolean tests on infinite binary sequences that
can compute one another with a single query whenever a finite
input prefix is fixed in advance. They form a strictly descending
chain under \emph{diligent reducibility}. Here the same query and
answer programs must work for every prefix, and one computable
automorphism of the binary tree matches input prefixes to query
prefixes. The chain has no greatest lower bound among total
Boolean tests or among problems allowing restricted domains
and multiple answers. In both
settings a greatest lower bound exists if one algorithm must
produce the reductions to all members of the chain. Our tests
are discontinuous only at the all-zero sequence and can be
evaluated by asking once whether a computed sequence contains
a one. For such tests, suppose the position of the first one
gives a computable bound on how far beyond it we must read. Two tests
are then diligently equivalent exactly when their finite tables
admit a computable tree matching with a computable set of
disagreements. Every strict comparison in this class admits a
strict intermediate.
\end{abstract}
\begin{center}\footnotesize
\textit{Keywords.} Weihrauch reducibility, Cantor space, computably enumerable sets, degree structures.\\[1pt]
\textit{2020 Mathematics Subject Classification.} Primary 03D78. Secondary 03D25, 03D30.
\end{center}

\section{One program for every prefix}\label{sec:intro}

Is every bit of an infinite binary sequence zero? Are all its
bits equal? A single use of either test answers the other. To
test for all zeros, prepend a zero and ask whether the bits agree.
To test for agreement, write zeros as we read the sequence until
both digits have appeared, then write ones forever. Ask whether
the sequence we have written is all zeros.

Knowing the first bit can separate the two questions. A one
settles the first. Neither bit settles the second, since a change
can occur arbitrarily late. Even if we can exchange the two
first-bit cases, we cannot use a test that is constant in one
case to decide agreement in both.

Suppose now that two tests can answer one another after
\emph{each} finite prefix. Can we choose the programs once and use
them for every prefix? This can fail even when the position of
the first one tells us how far into the remaining input to look.

\subsection{The comparison}

Let $\N=\{0,1,\ldots\}$. Cantor space $\Ca$ consists of infinite
binary sequences, with bits numbered from zero. A finite binary
word $w$ specifies the \emph{cylinder} $[w]$ of sequences beginning
with $w$. Write $\Tr$ for the tree of these words, $\eps$ for
the empty word at its root, $|w|$ for the length of $w$, and
$x\up n$ for the first $n$ bits of $x$. Juxtaposition denotes
concatenation. We write $0^k$ for $k$ zeros and $\zeros$ for
the infinite zero sequence.

A \emph{Boolean test} is a total function $f:\Ca\to\{0,1\}$.
It is continuous at $x$ if some prefix of $x$ determines the
answer. A program computing a bit must halt after reading finitely
many input bits, so every computable test is continuous. To
compute a sequence, a program must do this for each requested
output bit. A family of procedures is \emph{uniform} if one
program performs them with the family index as an extra input.
An index for a program is its number in a fixed effective listing
of programs.

A \emph{Weihrauch reduction} $f\leq_\W g$ uses a single query
to $g$. Partial computable procedures $J,H$ must produce a query
$J(x)$ and return $H(x,g(J(x)))=f(x)$ for every source input $x$.
On restricted domains the query must belong to the target domain.
On an incorrect reply $H$ may diverge or return any value. We treat
any nonbinary output of a bit procedure as undefined. For the
general definition see
\cite[Definition~3.1 of the preprint]{BGP}.

To relabel prefixes consistently we use a \emph{tree automorphism},
a bijection $\pi$ of $\Tr$ preserving the root and the parent
relation. It sends the children of $w$ to those of $\pi(w)$ in
either order. It acts on sequences by
$\widehat\pi(x)\up n=\pi(x\up n)$. A computable $\pi$ has a
computable inverse by finite search on each level.

\begin{definition}\label{def:dil}
A \emph{diligent reduction} from $f$ to $g$ consists of a computable
tree automorphism $\pi$ and partial computable procedures $J,H$
such that for every word $w$ and every $x\in[w]$,
\begin{equation}\label{eq:dil}
 J(w,x)\in[\pi(w)],\qquad H(w,x,g(J(w,x)))=f(x).
\end{equation}
We write $f\dil g$. The triple $(\pi,J,H)$ is a \emph{witness}.
\end{definition}

The root gives an ordinary Weihrauch reduction. At $w$ we must
ask our question in $[\pi(w)]$. For $x\in[w0]$ the queries at
$w$ and $w0$ may differ, but their prescribed prefixes must
respect the parent relation.

Identity programs give reflexivity. To compose two reductions,
run the second at $\pi(w)$ on the query of the first. Pass the
reply through the second answer program and then through the first.
The two matchings compose and each program receives a correct
reply, proving transitivity. In each comparison we use $\equiv$
with the appropriate subscript for reducibility both ways and
$<$ for reducibility in just one direction. A \emph{degree} is
an equivalence class. We call the Weihrauch degree the
\emph{ordinary} degree.

In the opening example let $f$ test for all zeros and $q$ for
agreement, with one denoting a positive answer. Then $f\sdil q$.
Use the identity matching. At a prefix of zeros, prepend zero to
the input. Elsewhere query the input and return zero. For the
reverse comparison, both restrictions of $q$ at the first level
are discontinuous, each at its constant sequence. One would have
to reduce to the constant restriction of $f$ on $[1]$. Substituting
its known reply would compute a discontinuous test.

For a fixed $\pi$, regard $w$ as an index and remove $w$ from
the input and $\pi(w)$ from the query. We are comparing the two
families $x\mapsto f(wx)$ and $y\mapsto g(\pi(w)y)$ by the same
programs for every $w$. This is the indexed Weihrauch comparison
of Trotta, Valenti and de Paiva \cite[Definition~5.10]{TVP}.
Here the families come from actual restrictions, and one
automorphism must match them throughout the tree.

\subsection{The case of a single discontinuity}

The \emph{limited principle of omniscience}, written $\LPO$,
asks whether a one occurs. We use the convention
$\LPO(\zeros)=0$ and $\LPO(x)=1$ otherwise. Let $\cl$ consist of
the tests $f\leq_\W\LPO$ whose only discontinuity is $\zeros$.
Each prefix $0^k$ lies on the path to this point. We call these
words the \emph{spine}. The child of $0^e$ off the spine is
$a_e=0^e1$.
Its cylinder $[a_e]$ is \emph{block} $e$, the set of inputs whose
first one is at position $e$. On removing $a_e$ we obtain a
\emph{tail} $x$ and write
\[
                        f_e(x)=f(a_e x).
\]

Each $f_e$ is continuous. To see why a fixed number of tail bits
suffices throughout the block, recall that every cover of $\Ca$
by cylinders has a finite subcover. Indeed, if a cover had none,
we could always choose a child whose cylinder has no finite
subcover. The resulting sequence lies in a member of the cover,
contradicting our choice at that length.

Apply this compactness argument to the cylinders on which $f_e$
is constant. They cover the tail space. Take the greatest word
length $m$ in a finite subcover.
All tails with the same first $m$ bits then have the same answer.
These answers form a \emph{finite table} of depth $m$, with one
\emph{cell} for each word of length $m$ (Figure~\ref{fig:blocks}).
The answer is its \emph{label}. A cell labelled one is positive.
Let $\bd$ consist of the tests in $\cl$ for which a computable
function $m(e)$ bounds the depth in each block. Knowing the bound
tells us which cell to read. The bit in that cell may still depend
noncomputably on $e$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=.84cm, every node/.style={font=\small}]
\draw[line width=1.1pt] (0,0)--(0,-3);
\draw[dashed] (0,-3)--(0,-3.55);
\foreach \i/\word/\address/\labeltext in {0/\eps/1/0,1/0/01/1,2/00/001/2}{
 \fill (0,-\i) circle(1.7pt);
 \node[left] at (-.1,-\i){$\word$};
 \draw (0,-\i)--(1.35,-\i);
 \fill (1.35,-\i) circle(1.45pt);
 \node[right] at (1.4,-\i){$[\address]$};
 \node[right] at (2.9,-\i){table for $f_{\labeltext}$};
}
\draw (4.9,-1)--(5.8,-1);
\draw (5.8,-1)--(6.7,-.15)--(7.7,.28) (6.7,-.15)--(7.7,-.58)
 (5.8,-1)--(6.7,-1.85)--(7.7,-1.42) (6.7,-1.85)--(7.7,-2.28);
\foreach \y/\b/\a in {.28/1/00,-.58/0/01,-1.42/1/10,-2.28/1/11}{
 \node[right] at (7.7,\y){$\a$};
 \node[right] at (8.65,\y){$\b$};
}
\node[below] at (8.1,-2.72){tail};
\node[below] at (9.05,-2.72){bit};
\end{tikzpicture}
\caption{The position of the first one selects the block. In
block $1$, with address $01$, the table uses two tail bits.
An input beginning with $0101$ reaches the cell $01$ and gives
answer zero.}\label{fig:blocks}
\end{figure}

A set $D\subseteq\N$ is \emph{computably enumerable} (c.e.) if a
program lists its members. Write $D(e)$ for its membership bit.
For an infinite c.e.\ set $D$ and $r\in\N$ define
\begin{equation}\label{eq:layers}
 F^D_r(\zeros)=0,\qquad
 F^D_r(a_e x)=
 \begin{cases}
 D(e)&\text{if }x\in[0^r],\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}

In block $e$, the test $F^D_0$ has value $D(e)$ everywhere.
The test $F^D_1$ has that value on $[a_e0]$ and is zero on
$[a_e1]$. For fixed $e$ a program can store $D(e)$ and answer
either test. Now try to reduce $F^D_0$ to $F^D_1$ in every block
at once. As we shall see, the matching must fix each block.
Whichever way it matches the two halves, we can find the half
sent to $[a_e1]$. Running the answer program there with reply
zero would compute $D(e)$ from $e$, which is impossible for
noncomputable $D$.

\subsection{Results and related work}

For every test in $\cl$, the restriction to a spine cylinder has
ordinary degree $\LPO$ and every other cylinder has a computable
restriction (Proposition~\ref{prop:spine}). Brattka and Pauly
\cite[Definition~3.17]{BP} ask a different question about
restrictions. An open set is a union of cylinders. A set is closed
if its complement is open, and \emph{clopen} if it is both open
and closed. A degree has the
\emph{fractal} property if some representative on the space of
sequences of natural numbers retains its degree on every clopen
set meeting its domain. Here we compare the given representatives
and require uniformity across restrictions.

For $f,g\in\bd$, refine both tables to the same depth in each
block. By Theorem~\ref{thm:equiv}, $f\eqdil g$ precisely when we
can computably match the finite trees and decide where the matched
labels differ. Why does one matching suffice? Following the forward and
reverse matchings alternately brings us back to the initial cell.
The programs determine the labels around this cycle up to
simultaneous complementation, which preserves the differences.
We can therefore keep the forward matching even when the reverse
one is different. This fact lets us construct a strict intermediate
between any two strictly comparable degrees in $\bd$
(Theorem~\ref{thm:dense}).

For noncomputable c.e.\ $D$, increasing $r$ in \eqref{eq:layers}
gives a strictly decreasing chain. A lower bound reduces to
every member of the chain, and a greatest one would be above
every other lower bound. The outcome depends on how we ask for
these reductions.
\begin{itemize}
\item If each $r$ may have its own witness, there is no greatest
lower bound among total Boolean tests
(Theorem~\ref{thm:inf}). A separate argument gives the same
conclusion when problems may have restricted domains and allow
several answers (Theorem~\ref{thm:partial}).
\item If one program must produce the witness from $r$, a greatest
lower bound exists even in this larger order. In block $e$ its
table depends on when $e$ enters the enumeration of $D$. Within
$\bd$ the greatest uniform lower bound has degree $\LPO$
(Theorem~\ref{thm:uniform}).
\end{itemize}

Higuchi and Pauly \cite[Proposition~3.16]{HP} rule out a greatest
lower bound for strictly decreasing sequences of ordinary
Weihrauch degrees when, for each successive pair, a computable
map takes inputs of the first problem to inputs of the next.
Here all the ordinary degrees coincide. The obstruction comes
from the two children of a single prefix, as in the comparison
of $F^D_0$ with $F^D_1$.

Only Appendix~\ref{sec:mixed}, on the information needed to
produce witnesses, uses the companion paper \cite{Iso}.
Section~\ref{sec:normal} explains why every
matching between tests in $\cl$ fixes each block.

\section{What the first one reveals}\label{sec:normal}

Fixing a block makes a test in $\cl$ computable. Can we obtain the
program for that block from its index? We first separate two uses
of compactness. A continuous Boolean test has a finite table. If
we also have a program computing the test, we can find such a table.

\begin{lemma}\label{lem:table}
From a program for a total computable function on $\Ca$ with values
in a finite set one can compute a finite table for the function.
\end{lemma}
\begin{proof}
Simulate the program on all finite words, giving each simulation
more time in turn. Record a word and its output as soon as the
program halts without asking for a bit beyond the word. Every
infinite input has a recorded prefix, since the computation on
that input uses only finitely many bits.

After each new record, let $m$ be the greatest length recorded so
far. Check whether every word of length $m$ extends some recorded
word. Compactness ensures that this finite check eventually
succeeds. Each word of length $m$ then inherits the answer on any
recorded prefix, since two such answers agree on every common
extension.
\end{proof}

A call to $\LPO$ gives a different kind of information. We may be
able to recognize that an initial prediction is wrong without ever
receiving confirmation that it is right. Call a set $U$
\emph{effectively open} if a program lists cylinders whose union
is $U$. Write $\chi_U$ for its membership test and $\oplus$ for
addition modulo two, applied pointwise to tests.

\begin{lemma}\label{lem:open}
A Boolean test $f$ satisfies $f\leq_\W\LPO$ exactly when
$f=B\oplus\chi_U$ for a computable Boolean test $B$ and an
effectively open set $U$. These descriptions convert uniformly.
Moreover $f\eqdil\chi_U$ with the identity matching.
\end{lemma}
\begin{proof}
Let $J,H$ witness $f\leq_\W\LPO$. To predict $f(x)$, run $H(x,0)$
while searching $J(x)$ for a one. If the computation returns a bit
first, use that bit as $B(x)$. If a one appears first, wait for
$H(x,1)$ and use its answer. Break ties in a fixed order. When
$J(x)=\zeros$, the reply zero is correct and the first computation
must halt. Once a one appears, the reply one is correct and the
second computation must halt. Thus $B$ is total and computable.

A wrong prediction is possible only if $J(x)$ contains a one.
Wait for one and compare $H(x,1)$ with $B(x)$. A disagreement
depends on finitely many bits of $x$, so enumerating the finite
computations that detect it lists cylinders covering exactly
$U=\{x:f(x)\ne B(x)\}$.

Conversely, write zeros while waiting for a listed prefix of $x$
and ones thereafter. Applying $\LPO$ to this sequence gives
$\chi_U(x)$, from which we recover $f(x)$ by adding $B(x)$ modulo
two. To pass between $f$ and $\chi_U$ on any cylinder, query $x$
itself and make the same adjustment. All these operations are
uniform in the given programs.
\end{proof}

\begin{proposition}\label{prop:spine}
For $f\in\cl$, the restrictions of $f$ to $[0^k]$ are uniformly
Weihrauch equivalent to $\LPO$. All other restrictions are individually
computable. Every diligent reduction between tests in $\cl$ fixes
each $0^k$ and each $a_e$.
\end{proposition}
\begin{proof}
Write $f=B\oplus\chi_U$ as in Lemma~\ref{lem:open}. Near each point
$B$ is constant, so $f$ and $\chi_U$ have the same discontinuities.
In particular $\zeros\notin U$, since $U$ is open, and every
$[0^k]$ meets $U$, since otherwise $\chi_U$ would be constant near
$\zeros$.

The reduction to $\LPO$ already works on every $[0^k]$. In the
other direction we must turn the first one in an input into a
visit to $U$ while keeping the query in $[0^k]$. Send $\zeros$ to
itself. If the first one occurs at position $i$, search the list
for $U$ for a cylinder meeting $[0^{k+i+1}]$. Two cylinders meet
exactly when one defining word extends the other. Pad the longer
word with zeros to obtain a point in the intersection.

This query is computable even when the input is $\zeros$. To write
bit $n$, inspect the first $n$ input bits. If all are zero, output
zero, since any first one at $i\ge n$ still forces bit $n$ of the
query to be zero. Otherwise the search just described terminates.
Adding $B$ at the query point to the reply gives the required
$\LPO$ bit, uniformly in $k$.

Every cylinder off the spine lies in one block, where a fixed
finite table computes the restriction. If a diligent reduction
sent a spine word off the spine, we could substitute that table
for the target and compute a discontinuous restriction of the
source. Hence the matching fixes every $0^k$. It also fixes $a_k$,
the other child of $0^k$ besides $0^{k+1}$.
\end{proof}

The tests $F^D_r$ in \eqref{eq:layers} belong to $\bd$. As $e$
enters $D$, list the positive cylinder $[a_e0^r]$. These cylinders
meet every neighborhood of $\zeros$ because $D$ is infinite, and
$r$ bounds the depth of every block.

A \emph{code} for $f\in\cl$ supplies programs for $f\leq_\W\LPO$
under the stated promise on discontinuities. For $\bd$ it also
supplies a computable depth bound. Our uniform constructions take
valid codes and the indicated witnesses as input. They need no
test for validity.

Henceforth, when we specify a reduction between tests in $\cl$
only on the blocks, we use Proposition~\ref{prop:spine} on the
spine. For each $[0^k]$ we reduce the source restriction to
$\LPO$ and then $\LPO$ to the target restriction, uniformly
in $k$.

\section{Matching finite tables}\label{sec:finite}

Let $f,g\in\bd$ and take the pointwise maximum $m(e)$ of their
depth bounds. Write $2^r$ for the words of length $r$ and
$2^{\le r}$ for the tree of words of length at most $r$.
In block $e$ we call each $\alpha\in 2^{m(e)}$ a \emph{cell},
identifying it with the tail cylinder $[\alpha]$. At depth zero
there is just one cell, the empty word. Each test is constant on
each cell, so we can specify its label by a single evaluation,
\[
 c(e,\alpha)=f_e(\alpha\zeros),\qquad
 d(e,\alpha)=g_e(\alpha\zeros).
\]

A \emph{matching} is a uniformly computable family $P_e$ of
automorphisms of $2^{\le m(e)}$. Even on the last level, the
matching must respect the tree. For example, siblings must go to siblings.

At the prefix $a_e\alpha$, all permitted queries have the same
reply. A \emph{decoder} recovers the source label from the cell
and this reply. We write $\dn=b$ to say that a computation halts
with value $b$.

\begin{theorem}[One direction]\label{thm:cells}
We have $f\dil g$ exactly when there are a matching $P$ and a
partial computable bit procedure $\theta$ satisfying
\begin{equation}\label{eq:decoder}
             \theta(e,\alpha,d(e,P_e\alpha))\dn=c(e,\alpha)
\end{equation}
for every cell. There is no condition on $\theta$ at the other
reply. Witnesses convert uniformly in both directions.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:spine}, the automorphism of a reduction
fixes every $a_e$. Its first $m(e)$ levels below $a_e$ give $P_e$.
At $w=a_e\alpha$ the query belongs to $[a_eP_e\alpha]$ and hence
receives the bit $d(e,P_e\alpha)$. Taking
$\theta(e,\alpha,b)=H(w,w\zeros,b)$ gives \eqref{eq:decoder}.

Conversely, fix the spine, use $P_e$ through level $m(e)$ of each
block and copy all subsequent bits unchanged. This defines a
computable tree automorphism $\pi$. Given an off-spine prefix $w$
and $x\in[w]$, read the block $e$ and cell $\alpha$ from $x$.
Query $\widehat\pi(x)$ and apply \eqref{eq:decoder} to the reply.
If $w$ ends before the cell, we are free to read the remaining bits
of the cell from $x$. If $w$ extends beyond the cell, copying the
later bits keeps the query in $[\pi(w)]$. The spine convention
completes the reduction.
\end{proof}

\begin{corollary}\label{cor:finite}
Allow a single program at $w$ to ask finitely many questions of $g$
in $[\pi(w)]$, choosing each from the previous answers. The number
can depend on the input and replies. For $f,g\in\bd$ this gives
exactly $f\dil g$.
\end{corollary}
\begin{proof}
Suppose first that such a program sends a spine word off the
spine. A single fixed finite table then answers every query in
the run, giving the same contradiction as in
Proposition~\ref{prop:spine}. Hence the matching fixes the blocks.
At $a_e\alpha$ simulate the program on $a_e\alpha\zeros$, using
one bit $b$ for every reply. For $b=d(e,P_e\alpha)$ this is the
actual run, so it halts with the source label. This simulation is
the decoder in \eqref{eq:decoder}. Theorem~\ref{thm:cells} now
gives one query on every cylinder, including the spine.
\end{proof}

For ordinary Weihrauch reducibility, Westrick
\cite[Theorem~1 of the preprint]{Westrick} proves that a problem
with a computable instance admits a reduction of arbitrary finite
sequential use to one use if two successive uses already reduce to
one. In Corollary~\ref{cor:finite} the reason for the reduction to
one query is local. At a cell every permitted query has the same
answer, and on the spine we have an independent one-query reduction.

\subsection{Two directions with different matchings}

Number the cells by block and then lexicographically within
each block. This numbering and its inverse are computable from
$m$. Write $n=(e,\alpha)$, $Pn=(e,P_e\alpha)$ and use $c(n),d(n)$
for the two labels. If $P$ and $Q$ are the forward and reverse
matchings, a round trip may take $n$ to a different cell $QPn$.
Following the entire cycle will let us compare the labels.

\begin{lemma}\label{lem:cycle}
Suppose $P,Q$ are matchings and partial computable procedures
$\theta,\eta$ satisfy
\[
    \theta(n,d(Pn))=c(n),\qquad \eta(n,c(Qn))=d(n)
\]
for every cell $n$. Then $c(n)\oplus d(Pn)$ is computable uniformly
from these procedures and matchings.
\end{lemma}
\begin{proof}
Starting at $n_0=n$, put $n_{i+1}=QPn_i$ until the first return
to $n_0$. The cycle is finite because it stays in one block.
Read subscripts modulo its length. Put $x_i=c(n_i)$ and
$y_i=d(Pn_i)$. The two decoders give
\[
    \theta(n_i,y_i)=x_i,\qquad \eta(Pn_i,x_{i+1})=y_i .
\]
We can find a solution to these equations without knowing the
labels. Try every assignment of bits in parallel, accepting one
as soon as all its computations halt with the indicated outputs.
The true labels guarantee success. Write $(x'_i,y'_i)$ for the
first solution found.

How much can this solution differ from the true one? If
$y_i=y'_i$, applying $\theta$ gives $x_i=x'_i$. If
$x_{i+1}=x'_{i+1}$, applying $\eta$ gives $y_i=y'_i$. In terms
of the bits recording disagreements, we have
\[
    x_i\oplus x'_i\ \leq\ y_i\oplus y'_i\
              \leq\ x_{i+1}\oplus x'_{i+1}.
\]
Following the cycle gives a chain of inequalities ending at its
starting bit. Thus every inequality is an equality. The solution
we found agrees everywhere with the true labels or complements
all of them. In either case $x'_0\oplus y'_0=x_0\oplus y_0$.
\end{proof}

\begin{theorem}[Equivalence]\label{thm:equiv}
For $f,g\in\bd$ we have $f\eqdil g$ exactly when some matching $P$
makes the function
\[
                  \delta(n)=c(n)\oplus d(Pn)
\]
computable. Given reductions both ways, we can take the matching
of the given forward reduction and compute $\delta$ uniformly.
\end{theorem}
\begin{proof}
For the forward implication, extract the two matchings and their
decoders by Theorem~\ref{thm:cells} and apply Lemma~\ref{lem:cycle}.
Conversely, at source cell $n$ add $\delta(n)$ modulo two to the
reply. In the reverse direction match by $P^{-1}$ and add
$\delta(P^{-1}j)$ at cell $j$. Both decoders satisfy
\eqref{eq:decoder} in their respective directions.
\end{proof}

If $P$ fixes two sibling cells and $Q$ interchanges them,
checking either cell alone misses an equation. The cycle uses
both cells without having to decide whether any unused computation
halts.

\section{Enumerable sets and intermediate degrees}\label{sec:density}

Once we fix a matching in Theorem~\ref{thm:cells}, the question
is how to recover one bit from another at the same index.

\subsection{Decoding one bit at the same index}

For sets $C,D\subseteq\N$, write $C\bt D$ if a partial computable
procedure $\theta$ satisfies
\[
                        \theta(e,D(e))\dn=C(e)
                        \quad\text{for all }e.
\]
The two \emph{columns} of the decoder $\theta$ correspond to the
two possible replies. Only the column selected by $D(e)$ must halt.

This comparison is a special case of one introduced by Kuyper
\cite[Definition~3.1 of the preprint]{Kuyper}. A \emph{mass problem}
is a set of sequences, and solving it means producing a member.
For two families of such problems indexed by $e$, Kuyper asks for
one procedure that takes $e$ and a solution of the second problem
at $e$ to a solution of the first at $e$. Here each problem has
one solution, the constant sequence with value $C(e)$ or $D(e)$.
We can read the bit from the sequence or repeat the bit forever.

The symmetric difference $C\sm D$ consists of the indices where
the bits disagree. Apply Lemma~\ref{lem:cycle} with one cell per
block. Each cycle has length one, and the result gives the forward
implication in
\begin{equation}\label{eq:xor}
            C\eqbt D\quad\Longleftrightarrow\quad
            C\sm D\text{ is computable}.
\end{equation}
For the converse, flip the reply exactly on $C\sm D$. For infinite
c.e.\ sets $C,D$, the depth-zero case of Theorem~\ref{thm:cells}
gives
\begin{equation}\label{eq:constant}
                  F^C_0\dil F^D_0\quad\Longleftrightarrow\quad C\bt D.
\end{equation}
For example, $\N\bt C$ by the constant decoder with value one,
whereas $C\bt\N$ would compute $C$. Thus for noncomputable c.e.\
$C$ we have $\LPO=F^{\N}_0\sdil F^C_0$, although the restrictions
to each fixed cylinder have equal ordinary degrees.

A \emph{split} of a c.e.\ set $D$ is a c.e.\ set $A\subseteq D$ for
which $D\setminus A$ is also c.e. We write $\dot\cup$ for disjoint
union.

\begin{lemma}\label{lem:split}
For c.e.\ sets $C,D$, we have $C\bt D$ exactly when
$C=A\,\dot\cup\,Q$ for a split $A$ of $D$ and a computable set $Q$.
The construction is uniform from the enumerations and the decoder.
\end{lemma}
\begin{proof}
Let $\theta$ decode $C$ from $D$. On learning that $e\in D$ we
can use $\theta(e,1)$, so the indices in $D\setminus C$ can be
enumerated. We need a computable part of $C$ that contains all of
$C\setminus D$.

For each $e$ run three searches together, for entry into $C$, for
entry into $D$, and for $\theta(e,0)$ to halt with zero. Put $e$
in $Q$ exactly when the first search wins, resolving ties in a
fixed order. One search must finish, since outside $C\cup D$ the
third one does. If $e\in C\setminus D$, only the first can finish,
because $\theta(e,0)$ must return one. This proves
$C\setminus D\subseteq Q\subseteq C$.

Now $A=C\setminus Q$ is a c.e.\ subset of $D$, and
$D\setminus A=(D\setminus C)\cup(D\cap Q)$ is c.e.\ as well.
Conversely, given the decomposition, return $Q(e)$ on reply zero.
On reply one, return one if $e\in Q$. Otherwise wait for $e$ to
appear in one of $A,D\setminus A$ and report whether it appears
in $A$. On a correct reply this wait is needed only for $e\in D$.
\end{proof}

The splits of $D$ form a Boolean algebra under union, intersection
and complement relative to $D$. In its quotient by the computable
splits we identify two splits when their symmetric difference is
computable. We spell out the order in this quotient because the
same order will be used for the cell labels of nonconstant tests.

\begin{proposition}\label{prop:algebra}
Within the degrees of the $F^C_0$ for infinite c.e.\ $C$, the
interval below $F^D_0$ is isomorphic to the Boolean algebra of
splits of $D$ modulo computable symmetric difference.
\end{proposition}
\begin{proof}
For splits $A,B$ of $D$, suppose $A\bt B$. Lemma~\ref{lem:split}
provides a computable $Q$ with $A\setminus B\subseteq Q\subseteq A$.
On $Q$ we can decide membership in $B$ by waiting for entry into
$B$ or $D\setminus B$, since $Q\subseteq D$. Hence
$A\setminus B=Q\setminus B$ is computable. Conversely, if
$A\setminus B$ is computable, decompose $A$ into $A\cap B$ and
$A\setminus B$. The former is a split of $B$, with other half
$B\cap(D\setminus A)$. Lemma~\ref{lem:split} gives $A\bt B$.

Computable splits form an ideal. They are closed under finite
unions, and any split contained in a computable split is computable
by the same waiting argument. In the quotient, the class of $A$
lies below that of $B$ exactly when $A\setminus B$ belongs to this
ideal. We have just proved that this is the decoder order, and
\eqref{eq:xor} gives the same equality in both orders.

Every c.e.\ $C\bt D$ differs from a split of $D$ by the computable
set $Q$ in Lemma~\ref{lem:split}. In the opposite direction, each
infinite split gives a constant-block test. A finite split has
the bottom degree, represented by $F^{\N}_0$. The identification
now follows from \eqref{eq:constant}.
\end{proof}

For noncomputable $D$ this quotient is \emph{atomless}, meaning
that each nonzero element has a strictly smaller nonzero element.
For the algebra and this property see Cholak and Harrington
\cite[Definition~1.1 and Lemma~2.2 of the preprint]{CH}. Proposition~\ref{prop:algebra}
identifies the interval within the constant-block suborder. Other
degrees can occur below $F^D_0$ when the blocks need not be constant.

\subsection{Density without a promise on the labels}

Friedberg's splitting theorem \cite[Part~I]{Friedberg} gives
a decomposition of any noncomputable c.e.\ set into two disjoint
noncomputable c.e.\ sets. Given an enumeration index, we can
obtain indices for both parts uniformly under this promise
\cite[Lemma~2.2, Theorem~2.5 and Corollary~2.7 of the author version]{Cholak}.

\begin{lemma}\label{lem:interpolate}
Given c.e.\ sets $X\sbt Y$ and a forward decoder, one can uniformly
enumerate a c.e.\ set $Z$ such that $X\sbt Z\sbt Y$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:split}, $X$ is equivalent to a split $A$ of $Y$.
If $Y\setminus A$ were computable, \eqref{eq:xor} would give
$A\eqbt Y$. Split this noncomputable remainder into two
noncomputable c.e.\ sets $B_0,B_1$ and put $Z=A\cup B_0$. The
three sets $A,Z,Y$ are nested splits of $Y$. Their successive
differences are $B_0$ and $B_1$, so both comparisons are strict
by the criterion in the proof of Proposition~\ref{prop:algebra}.
The split construction and the enumeration of $Z$ are uniform.
\end{proof}

For a test in $\bd$ the set of positive cells need not be c.e.
Even after we obtain equivalent tests with c.e.\ sets of positive
cells, we must exclude every possible reverse matching.

\begin{theorem}[Density]\label{thm:dense}
If $f,g\in\bd$ and $f\sdil g$, there exists $h\in\bd$ with
$f\sdil h\sdil g$. Its code and an enumeration of its positive
cells are uniform in the two codes and a forward witness under
the promise of strictness.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:open}, replace each endpoint by an equivalent
membership test for an effectively open set. The adjustment at
each endpoint is a computable Boolean test, so Lemma~\ref{lem:table}
gives a finite depth for it on all of $\Ca$. Enlarge the common
block bound to include both depths. Each adjustment, and hence
each new test, is now constant on each cell. To enumerate the
positive cells, wait for a listed prefix of the zero extension
$a_e\alpha\zeros$ of each cell.

Let $X,Y$ be these two c.e.\ sets of cells. Transport the forward
witness through the two adjustments, which use identity matchings.
Its matching $P$ gives $X\bt Y\circ P$ by Theorem~\ref{thm:cells},
where $(Y\circ P)(n)=Y(Pn)$. A decoder for $Y\circ P\bt X$
would give a reverse reduction by taking $n=P^{-1}j$ at target
cell $j$. Thus the comparison is strict. Lemma~\ref{lem:interpolate}
gives a c.e.\ set $Z$ with
\[
                           X\sbt Z\sbt Y\circ P.
\]
Define $h$ to be zero at $\zeros$ and to have labels $Z$ on the
same cells. Its positive set is effectively open. Since $X\sbt Z$,
the set $Z$ is noncomputable and hence infinite. Each block has
only finitely many cells, so the positive cylinders accumulate at
$\zeros$. This is the only discontinuity of $h$, and the enlarged
bound witnesses $h\in\bd$. Listing its positive cylinders gives a
code by Lemma~\ref{lem:open}.

The two decoders yield $f\dil h$ with the identity matching and
$h\dil g$ with matching $P$, after undoing the adjustments.
Suppose a reverse reduction exists at either endpoint. Apply
Theorem~\ref{thm:equiv} to the adjusted tests, retaining the
forward matching just used. At the lower endpoint we obtain a
computable $X\sm Z$, and at the upper endpoint a computable
$Z\sm(Y\circ P)$. Each conclusion contradicts the corresponding
strict inequality by \eqref{eq:xor}. This excludes every reverse
matching and proves the required strictness.
\end{proof}

\subsection{Two tests with no common upper bound in the class}

Can two constant-block tests always reduce to a common test in
$\cl$, perhaps one with no computable depth bound? For an
effectively open set $U$, consider the c.e.\ set of indices
$\hit(U)=\{e:[a_e]\cap U\ne\varnothing\}$. To enumerate it, test
the words listed for $U$ for compatibility with the block addresses.

\begin{proposition}\label{prop:upper}
There exist infinite c.e.\ sets $C,D$ such that $F^C_0$ and $F^D_0$
have no common upper bound in $\cl$.
\end{proposition}
\begin{proof}
Suppose $F^C_0\dil g$ with $g\in\cl$. By Lemma~\ref{lem:open} we
can replace $g$ by $\chi_U$ for an effectively open $U$. We show
that $C\bt\hit(U)$. On input zero to the decoder, run the answer
program at $a_e$ on $a_e\zeros$ with reply zero. This is correct
if the entire block misses $U$. On input one, wait for a listed
cylinder meeting the block. Using the longer of the two defining
words, find $v$ with $[v]\subseteq U\cap[a_e]$. Run the answer
program at $w=\pi^{-1}(v)$ on $w\zeros$ with reply one. The
matching fixes $a_e$, so the source value is $C(e)$, and the
target reply is forced by $[v]\subseteq U$. Thus the same c.e.\
set $\hit(U)$ bounds every constant-block test below $g$ in the
bit comparison.

It suffices to construct $C,D$ with no common c.e.\ upper bound
for $\bt$. List all triples $(E,\theta,\eta)$ consisting of an
enumeration program for a c.e.\ set and two partial computable
decoders. Assign the $i$th triple its own index $e=2i$. Put every
odd number into both $C$ and $D$ to make them infinite. At each
even index start with $(C(e),D(e))=(0,0)$ and proceed as follows,
running all triples in parallel.

Let $b$ be the current membership bit of $e$ in the enumeration
of $E$. Watch $\theta(e,b)$ and $\eta(e,b)$. If both have returned
zero while $b$ is current, enumerate $e$ into $C$. If $b=1$, stop
work at $e$. If $b=0$, wait for $e$ to enter $E$ and for the two
computations on column one to return $(1,0)$. Then enumerate $e$
into $D$.

Suppose the two decoders were correct. If we never put $e$ in
$C$, the final column must eventually give $(0,0)$, triggering
that very action. Once $e$ enters $C$, the current column is
wrong. It can change only from zero to one. If it does, correctness
requires $(1,0)$ on column one, which triggers entry into $D$ and
makes this last column wrong as well. This defeats every triple.
\end{proof}

Among all tests the pair does have a common upper bound. Set
$g(0x)=F^C_0(0x)$ and $g(1x)=F^D_0(0x)$. Use the identity matching
for $F^C_0$ and interchange the first bits for $F^D_0$, copying
all later bits. On the source branch $[0]$ the matched input
gives the desired answer. On $[1]$ return the fixed bit $C(0)$
or $D(0)$ after any permitted query. At the root the first input
bit selects the procedure. The two branches of $g$ each contain
a discontinuity, so $g$ lies outside $\cl$.

\Needspace{11\baselineskip}
\section{How far into a block must we look?}\label{sec:depth}

\subsection{The shape of a finite table}

In $F^D_r$ the bit $D(e)$ occurs on one prescribed part of the
block. What changes if we place the bit on several cells? Let
$(P_e)$ and $(Q_e)$ now denote uniformly computable families of
nonempty clopen sets of tails, each given by a finite table.
Call the cells belonging to these sets \emph{marked}. For
infinite c.e.\ sets $C,D$ put $f(\zeros)=g(\zeros)=0$ and
\[
           f_e=C(e)\chi_{P_e},\qquad g_e=D(e)\chi_{Q_e}.
\]
In block $e$ the positive cells of $f$ are the marked cells
if $e\in C$, and there are none otherwise. Since the patterns
are nonempty and we can list their cylinders on entry, both
tests belong to $\bd$.

Refine the tables to a common depth in each block. Let $I$ consist
of the indices $e$ for which no tree automorphism through that
depth sends all marked cells of $P_e$ into marked cells of $Q_e$.
Finite search decides membership in $I$.

\begin{proposition}\label{prop:masks}
We have $f\dil g$ exactly when $C\bt D$ and $C\cap I$ is computable.
\end{proposition}
\begin{proof}
Suppose we have the matching and decoder of Theorem~\ref{thm:cells}.
Choose any marked source cell. Its label is $C(e)$. Given $D(e)$,
we can determine its matched label, which is $D(e)$ or zero
according to the target pattern. The decoder therefore gives
$C\bt D$. For $e\in I$, some marked source cell must go to an
unmarked cell. Find one and give the decoder the known reply zero.
This computes $C(e)$ on $I$, so $C\cap I$ is computable.

Conversely, on $I$ match by the identity and compute the source
label using $C\cap I$. Off $I$, search for an automorphism sending
the marked part of $P_e$ into that of $Q_e$. On an unmarked source
cell return zero. On a marked cell the actual reply is $D(e)$, so
the given decoder returns $C(e)$. This proves \eqref{eq:decoder}.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=.73cm,every node/.style={font=\small}]
\foreach \offset/\name in {0/Same parent,6.6/Different parents}{
\begin{scope}[xshift=\offset cm]
\node at (0,.58) {\name};
\draw (0,0)--(-1.05,-1)--(-1.68,-2)
 (-1.05,-1)--(-.42,-2)
 (0,0)--(1.05,-1)--(.42,-2)
 (1.05,-1)--(1.68,-2);
\foreach \x/\a in {-1.68/00,-.42/01,.42/10,1.68/11}{
 \draw[fill=white] (\x,-2) circle(2.6pt);
 \node[below] at (\x,-2.16) {$\a$};}
\fill (-1.68,-2) circle(2.6pt);
\end{scope}}
\fill (-.42,-2) circle(2.6pt);
\fill (7.02,-2) circle(2.6pt);
\end{tikzpicture}
\caption{The marked leaves $00,01$ on the left are siblings.
The marked leaves $00,10$ on the right have different parents.
A tree automorphism preserves this distinction, so neither pair
can be sent into the other.}\label{fig:shape}
\end{figure}

Repeat the two patterns in Figure~\ref{fig:shape} in every block
and take $C=D$ noncomputable and c.e. In either direction
$I=\N$, so Proposition~\ref{prop:masks} gives incomparable tests.

For single cylinders only the lengths matter. A tree automorphism
can send a cylinder of length $m$ into one of length $n$ precisely
when $m\ge n$. Indeed, it can send its defining word to any word
of the same length, and the image must extend the target word.
Fix a noncomputable c.e.\ set $D$ for the rest of this section
and Section~\ref{sec:infimum}, and write $F_r=F^D_r$. To compare
$F_{r+1}$ with $F_r$ we can use the identity. In the other
direction every block belongs to $I$, which would require $D$
to be computable. Hence
\begin{equation}\label{eq:chain}
                 F_0>_{\mathrm{dil}} F_1>_{\mathrm{dil}}
                 F_2>_{\mathrm{dil}}\cdots .
\end{equation}

\subsection{A table revealed on entry}

Instead of choosing the length in advance, let the time at which
$e$ enters $D$ determine how much of block $e$ carries its bit.
Fix an enumeration in computable finite stages
$D_0\subseteq D_1\subseteq\cdots$ with union $D$. For $e\in D$
write $s_e$ for its first stage of entry. Define the \emph{delayed
test} $A$ by $A(\zeros)=0$ and
\begin{equation}\label{eq:delay}
 A_e(x)=\begin{cases}
           \chi_{[0^{s_e+1}]}(x)&e\in D,\\
           0&e\notin D .
        \end{cases}
\end{equation}
We can list $[a_e0^{s_e+1}]$ at entry, so $A\in\cl$. No computable
depth bound $m$ can work for $A$. On a block with $e\in D$, the
tails $\zeros$ and $0^{s_e}1\zeros$ agree for $s_e$ bits and give
different answers. Thus $s_e<m(e)$, and checking the stages below
$m(e)$ would decide $D$.

One feature of $A$ survives much more general choices of tables.
At the zero tail of block $e$ the answer is always $D(e)$. We
allow this distinguished tail to vary computably with $e$.

Let $C$ be an infinite c.e.\ set with a fixed enumeration. Call
block $e$ \emph{active} when $e\in C$. On entry at stage $t_e$ a
program eventually supplies a finite table for a clopen set $U_e$.
Suppose we have uniformly computable points $z_e$, one for every
index, with $z_e\in U_e$ whenever $e\in C$. We call $z_e$ an
\emph{anchor}. The associated test $h$ is zero at $\zeros$ and
on inactive blocks, and $h_e=\chi_{U_e}$ on active blocks. Thus
$h_e(z_e)=C(e)$. Listing the positive cylinders as the tables
arrive shows that $h\in\cl$. We say the sets \emph{shrink with
entry time} if
\[
                       U_e\subseteq[z_e\up(t_e+1)]
                       \qquad(e\in C).
\]

\begin{lemma}\label{lem:away}
Under this shrinking condition one can compute a table for $h_e$
on $[\tau]$ uniformly whenever $\tau$ is not a prefix of $z_e$.
\end{lemma}
\begin{proof}
Find the first position $i<|\tau|$ at which $\tau$ and $z_e$
disagree. Check the stages strictly below $i$. If $e$ entered
at one of them, wait for the table and restrict it to $[\tau]$.
Otherwise any entry has $t_e\ge i$, so every point of $U_e$ must
agree with $z_e$ at position $i$. In that case the zero table
works, as it does when there is no entry. For $i=0$ there are no
stages to check.
\end{proof}

Shrinking lets us compute the source test away from its anchor.
For the target we need only the ability to read its membership
bit at the anchor.

\begin{theorem}\label{thm:shrink}
Let $h$ be as above with shrinking sets and let $g$ have arbitrary
tables supplied on entry into an infinite c.e.\ set $E$, with
anchors $y_e$ and zero values elsewhere. Then
\[
                         h\dil g\quad\Longleftrightarrow\quad C\bt E.
\]
\end{theorem}
\begin{proof}
Given a reduction, use its programs at $a_e$ on $a_e z_e$. The
matching fixes $a_e$. To decode from $E(e)$, supply reply zero
on column zero. On column one, wait for the true target table
and evaluate it on the tail of the query. On the actual column
the reply is correct and the output is $h_e(z_e)=C(e)$.

Conversely, fix a decoder for $C\bt E$. In block $e$ add
$z_e\oplus y_e$ to the tail bit by bit, using only the corresponding
initial segment on finite words. This computable tree automorphism
sends $z_e$ to $y_e$. At $a_e\tau$, if $\tau$ is a prefix of
$z_e$, we may query $a_e y_e$. Decode $C(e)$ from the reply
$E(e)$. If the decoded bit is zero, return zero. If it is one,
wait for the source table and evaluate it on the input. When
$\tau$ misses $z_e$, use Lemma~\ref{lem:away} and ignore the
reply to any permitted query. The spine convention applies.
\end{proof}

\begin{corollary}\label{cor:delayed}
We have $\LPO\sdil A\sdil F_r$ for every $r$. In fact, if
$f\in\bd$ and $f\dil A$, then $f\eqdil\LPO$.
\end{corollary}
\begin{proof}
The test $A$ has anchor $\zeros$ in every block, as do $F_r$ and
$\LPO=F^{\N}_0$. Theorem~\ref{thm:shrink} gives $A\dil F_r$
and excludes $A\dil\LPO$, since a decoder for $D\bt\N$ would compute $D$. Conversely, $\LPO$
reduces to every test in $\cl$ by the spine construction and the
constant answer one off the spine.

Suppose now that $f\dil A$ and $m$ bounds the depths of $f$.
For $|\alpha|=m(e)$ both children of $a_e\alpha$ have the same
source label. At least one of their images misses the zero tail
of block $e$. Choose such a child, compute the target table on
its image by Lemma~\ref{lem:away}, and simulate the reduction
on the zero extension of the chosen child. We have computed the
label of $\alpha$ uniformly in $e,\alpha$. Thus $f\dil\LPO$
by Theorem~\ref{thm:cells}, ignoring the target bit. Each $F_r$
belongs to $\bd$ and lies strictly above $\LPO$, since
$\LPO\dil F_{r+1}\sdil F_r$. Consequently $F_r\dil A$ is
impossible.
\end{proof}

A \emph{bounded representative} of $h$ is an equivalent test
in $\bd$. The corollary shows that $A$ has none. For a single
cylinder in each active block we can dispense with shrinking.

\begin{proposition}\label{prop:anchor}
Suppose each active set $U_e$ of an anchored test $h$ is a single
cylinder $[u_e]$. If $h\eqdil g$ for some $g\in\bd$, then $h$ itself
has a computable depth bound.
\end{proposition}
\begin{proof}
Let $m$ bound the depths of $g$. We will recognize all active
blocks for which $m(e)$ is too small, allowing some shorter
cylinders to be recognized as well.

At $a_e$ run the forward query on $a_e z_e$ and read its first
$m(e)$ tail bits $\alpha$. The reply we need is the constant
label of this cell of $g$. Under the reverse matching, choose a
child $a_e\alpha b$ whose image misses $a_e z_e$. Run the reverse
answer program on the zero extension of this child with tentative
reply zero. Pass its output to the forward answer program at the
original input, treating nonbinary outputs as undefined.

If $e\notin C$, the tentative reply is correct. It is also
correct when $e\in C$ and $|u_e|>m(e)$, since $u_e$ is a prefix
of $z_e$ and the image child differs from $z_e$ within its first
$m(e)+1$ tail bits. In both cases we recover the true label of
the cell of $g$, so the composite halts with $C(e)$.

Run this computation while waiting for $e$ to enter $C$. If
entry occurs first or the computation returns one, wait for
the active table and use $|u_e|$. This wait is safe because on
a nonmember the computation returns zero. If zero is returned
first, use $m(e)$. In that case an active cylinder can have
length at most $m(e)$. These instructions give a total computable
bound regardless of the behavior on an incorrect tentative reply.
\end{proof}

For example, let $(\varphi_n)$ list the partial computable
numerical functions. Give every even block positive set $[0]$.
For $e=2n+1$, activate $[0^{v+1}]$ if $\varphi_n(e)$ returns $v$,
and otherwise leave the block inactive. The zero tail is an
anchor. A total candidate bound $\varphi_n$ fails at $2n+1$,
where the required depth is $\varphi_n(2n+1)+1$. By
Proposition~\ref{prop:anchor} this test has no bounded
representative.

\section{No greatest lower bound}\label{sec:infimum}

A lower bound of \eqref{eq:chain} reduces to every $F_r$. It is
greatest if every other lower bound reduces to it. For now, the
witnesses may depend on $r$ in a noncomputable way.

In each block, only one tail cylinder of length $r$ can receive
a nonzero answer from $F_r$. Elsewhere we can simulate a reduction
to $F_r$ with reply zero. We use this observation to construct a
competing lower bound for each proposed greatest one.

\subsection{Where a lower bound can change}

Since $\LPO$ is itself a lower bound, it suffices first to consider
a total Boolean test $g$ satisfying
\begin{equation}\label{eq:sandwich}
                 \LPO\dil g\dil F_r\qquad\text{for every }r.
\end{equation}
We put $g$ in coordinates in which its only discontinuity is
$\zeros$. Let $\pi$ be the matching in $\LPO\dil g$. Replace $g$
by $g\circ\widehat\pi$. The two tests reduce to each other via
$\pi$ and its inverse. Applying $\widehat\pi^{-1}$ to the old
queries gives a reduction of $\LPO$ to the new test with identity
matching.

Continue to write $g$ for this test. On every $[0^k]$ the
restriction of $g$ must be discontinuous somewhere. Otherwise
a finite table for it would compute the corresponding restriction
of $\LPO$. Thus every reduction $g\dil F_r$ fixes the spine,
since each off-spine restriction of $F_r$ is computable. It also
fixes each block. On block $e$ we can now simulate the reduction
to $F_0$ with the fixed bit $D(e)$, so $g_e$ is computable for
each $e$. This leaves $\zeros$ as the only possible discontinuity,
and there must be one. At the root we have $g\leq_\W F_0\leq_\W\LPO$.
Thus $g\in\cl$.

We need a table we can compute before we know whether $e$ will
enter $D$. Call it a \emph{baseline} for block $e$. We allow it
to be wrong only on blocks whose true tables we eventually obtain.

\Needspace{8\baselineskip}
\begin{lemma}[Baseline tables]\label{lem:baseline}
If $g\in\cl$ and $g\dil F_0$, there are uniformly computable finite
tables $B_e$ with $B_e=g_e$ for $e\notin D$. On entry of $e$ into
$D$ one can compute a finite table for the true $g_e$.
\end{lemma}
\begin{proof}
Fix the reduction to $F_0$. At $a_e$ its query always receives
$D(e)$. Start the table search of Lemma~\ref{lem:table} for
$x\mapsto H(a_e,a_e x,0)$ while waiting for $e$ to enter $D$.
Use the first table found as $B_e$ if the search finishes first.
If entry comes first, take the zero table for $B_e$. Outside $D$
the search is for a total program and gives the true table.
On entry into $D$, run the search with reply one to obtain the
true table for $g_e$.
\end{proof}

Fix these baselines once and for all. The set of tails where
block $e$ differs from its baseline is
\[
                        S_e=\{x:g_e(x)\ne B_e(x)\}.
\]
It is empty if $e\notin D$. Once $e$ enters $D$ we can compute
$S_e$ as a finite union of cylinders by comparing the two tables.

\begin{lemma}[Localization]\label{lem:thin}
Assume \eqref{eq:sandwich} in the coordinates just chosen. For
each fixed $r$ there is a computable set $Q_r\subseteq D$ such
that for $e\notin Q_r$, the set $S_e$ is contained in a single
length-$r$ cylinder. No uniformity in $r$ is assumed.
\end{lemma}
\begin{proof}
Fix $r$ and a witness for $g\dil F_r$. In block $e$ let $\beta_e$
be the unique word of length $r$ that the matching sends to $0^r$.
Every other word $\alpha$ of length $r$ goes to a cell on which
$F_r$ is zero, regardless of $D(e)$. At $a_e\alpha$ substitute
this reply in the answer program. Lemma~\ref{lem:table} computes
the true table on $[\alpha]$, uniformly in $e,\alpha$.

Compare all these tables with $B_e$. Put $e$ in $Q_r$ if a
difference occurs outside $[\beta_e]$. This is a finite check,
and a difference implies $e\in D$. On every remaining block
$S_e\subseteq[\beta_e]$, as required.
\end{proof}

\subsection{Choosing the depth at each entry}

We will build a test $L$ with one positive cylinder in each block
indexed by $D$. At entry we choose its depth $d(e)$. Put
$L(\zeros)=0$, let $L_e$ be zero for $e\notin D$, and set
\[
                    L_e=\chi_{[0^{d(e)}]}\qquad(e\in D).
\]
We will compute $d(e)$ after entry with $d(e)\le e$. Then $e$
itself bounds the depth of block $e$. The positive cylinders are
effectively enumerable and meet every spine cylinder, so $L\in\bd$.
To make $L$ a lower bound, we impose the condition
\begin{equation}\label{eq:finite}
              \{e\in D:d(e)<r\}\text{ is finite for every }r .
\end{equation}

Indeed, fix $r$ and store the finitely many exceptional indices in
\eqref{eq:finite} and their depths in a program. On these blocks
evaluate $L_e$ directly. On any other block, if the given tail
prefix is incompatible with $0^r$, return zero, since the positive
part, if present, lies inside $[0^r]$. In both cases we may ignore
the reply to any permitted query. At a compatible prefix query
an extension in $[0^r]$ within the block. The reply is $D(e)$.
On zero return zero. On one compute $d(e)$ and test the input
against $0^{d(e)}$. This gives $L\dil F_r$ by the identity
matching and the spine convention. The argument requires no
procedure for finding the exceptional indices from $r$.

\begin{theorem}\label{thm:inf}
For every noncomputable c.e.\ set $D$, the chain \eqref{eq:chain}
has no greatest lower bound among total Boolean tests.
More precisely, for every total Boolean lower bound $g$ there is
a lower bound $L\in\bd$ with $L\nleq_{\mathrm{dil}} g$. Thus there is no
greatest lower bound in $\bd$ or in $\cl$ either.
\end{theorem}
\begin{proof}
If $\LPO\nleq_{\mathrm{dil}} g$, take $L=\LPO$. Otherwise use
the coordinates above and fix the baselines of
Lemma~\ref{lem:baseline}. List all pairs $(J_n,H_n)$ of partial
computable query and answer programs. We will defeat each pair
regardless of which matching accompanies it. The choice $d(e)=n$
makes both children of $0^n$ positive in block $e$. If $S_e$ is
confined to one cell at depth $n+1$, at least one of the two
matched children sees only the baseline.

\smallskip
\noindent\textit{The trials.}
For $b=0,1$ put $w_b=a_e0^n b$ and $x_b=w_b\zeros$. Run
$J_n(w_b,x_b)$ and check that its output begins with $a_e$.
Read enough of the tail to evaluate $B_e$, then give this bit
to $H_n(w_b,x_b,\cdot)$. Write $T_n(e)$ for the event that both
trials pass the prefix check and return zero. A missing bit, a
wrong prefix or a failure to return zero cannot certify success.
We can recognize success by a finite computation, uniformly in
$n,e$, using just the computable baselines. No trial needs to wait for the true table supplied on entry.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=.8cm,every node/.style={font=\small}]
\node (p) at (0,0) {$0^n$};
\node (q) at (6.6,0) {$\tau$};
\node (l) at (-1.45,-1.25) {$0^n0$};
\node (r) at (1.45,-1.25) {$0^n1$};
\node (a) at (5.15,-1.25) {$\tau0$};
\node (b) at (8.05,-1.25) {$\tau1$};
\draw (p)--(l) (p)--(r) (q)--(a) (q)--(b);
\draw[->,dashed] (.45,0)--(6.15,0) node[midway,above] {matching in block $e$};
\node at (-1.45,-2.05) {answer $1$};
\node at (1.45,-2.05) {answer $1$};
\node[draw,rounded corners=2pt,inner sep=3pt] at (5.15,-2.05) {may change};
\node at (8.05,-2.05) {unchanged};
\end{tikzpicture}
\caption{In an active block, $d(e)=n$ gives both source children
value one. The matching sends $0^n$ to $\tau$. If the target
differs from its baseline in at most one cell of depth $n+1$,
at least one child of $\tau$ is unchanged. Two zero outputs in
the trials therefore certify an error, whichever child is unchanged.}
\label{fig:diagonal}
\end{figure}

\Needspace{9\baselineskip}
\smallskip
\noindent\textit{The construction.}
Process the elements of $D$ in order of entry, breaking ties by
index. On entry of $e$ at stage $s_e$, obtain the true table for
$g_e$ and compute $S_e$. Consider the unused $n\le e$ satisfying
both of the following conditions.
\begin{enumerate}
\item The trials for $T_n(e)$ have succeeded within $s_e$ steps.
\item The set $S_e$ meets at most one length-$(n+1)$ cylinder.
\end{enumerate}
Test the first condition by running a fixed simulation of each
pair of trials for $s_e$ steps from the start. The time spent
obtaining the true table has no effect on this limit. Test the
second by refining the tables to a common depth at least $n+1$.
If any $n$ qualifies, take the least, put $d(e)=n$ and mark $n$
used. If none qualifies, put $d(e)=e$ and mark nothing.

The work at each entry terminates. A depth below $r$ can come
from one of the $r$ indices $n<r$, each used at most once, or
from a default choice $e<r$. This proves \eqref{eq:finite}.

\smallskip
\noindent\textit{Verification.}
Suppose the pair with index $n$ witnesses $L\dil g$ with some
automorphism. If we used $n$ at $e$, both $x_b$ have value one
under $L$. The two matched cylinders lie in block $e$ and are
distinct at tail depth $n+1$. At least one misses $S_e$, so its
trial used the actual target reply. That trial returned zero,
contradicting correctness (Figure~\ref{fig:diagonal}).

We show that $n$ must be used. For every $e\notin D$ the
baseline is correct, the matching fixes $a_e$, and $L_e$ is zero.
Both trials therefore succeed. Now fix the computable
$Q_{n+1}\subseteq D$ from Lemma~\ref{lem:thin}. We claim that
infinitely many $e\in D\setminus Q_{n+1}$ satisfy $T_n(e)$
within $s_e$ steps.

If there were only finitely many, store this finite list in a
decision program for $D$. Accept the listed indices and all of
$Q_{n+1}$. On any remaining $e$, at stage $s$ check for entry
into $D$ and test whether $T_n(e)$ has succeeded within $s$ steps
of the same simulation. Accept on entry and reject on success
before entry. Outside $D$ success is guaranteed. On the remaining
members of $D$ the trial cannot succeed by stage $s_e$, so the
program accepts. This would decide $D$.

Infinitely many of the indices in the claim satisfy $e\ge n$.
Localization gives the second condition at every one of them.
While $n$ remains unused, only a smaller unused index can take
precedence over it, and each can do so just once. Hence $n$ must
be used, a contradiction.
\end{proof}

Only the witness for $g\dil F_0$ enters the construction of the
tables and of $L$. To verify the argument for pair $n$ we may
choose a witness for $g\dil F_{n+1}$ separately. This is where
the distinction between the two quantifiers matters.

\subsection{Allowing partial and multivalued problems}

A \emph{partial multivalued problem} $P$ on $\Ca$ assigns to each
$x$ in a domain $\operatorname{dom}(P)\subseteq\Ca$ a nonempty
set $P(x)$ of permitted answers. We use sequences as names for
answers, with a fixed computable encoding for bits. At a word $w$
the reduction must work on every $x\in[w]\cap\operatorname{dom}(P)$.
In \eqref{eq:dil} the query must lie in the target domain and in
$[\pi(w)]$, and the answer program must convert \emph{every}
permitted target reply into a member of $P(x)$. These reductions
compose because each intermediate answer is valid.

A greatest lower bound in this larger order could be multivalued
or have very few valid inputs. The baseline argument used a total
Boolean test. We can dispense with its tables by prescribing just
enough inputs to defeat each proposed reduction.

\begin{theorem}\label{thm:partial}
The chain \eqref{eq:chain} has no greatest lower bound in the order
of partial multivalued problems on Cantor space.
\end{theorem}
\begin{proof}
Let $P$ be any lower bound. For each $n$ fix a witness for
$P\dil F_{n+1}$, with no requirement that we can find it from
$n$. List all candidate triples of programs for a reduction to
$P$, allowing partial programs in the list. We will restrict
$F_0$ to a domain containing the points
\[
           \zeros,\qquad a_e\zeros\quad(e\in\N).
\]
and at most one further point $a_e0^n1\zeros$ for each $n$.
Call the restriction $R$. The choice of the extra points need
not be effective.

First, every such $R$ is a lower bound. Fix $r$ and match by the
identity. At a spine word copy the input through its first one
and replace all later bits by zeros, leaving $\zeros$ unchanged.
The query stays in the cylinder and $F_r$ gives the value of
$F_0$ on the original input. In a block, if the given tail prefix
is compatible with $0^r$, query an extension in $[0^r]$ in that
block. Otherwise a valid input can only be one of the finitely
many extra points for $n<r$. Store their block indices and the
corresponding bits $D(e)$ in the program. Make any permitted
query and return the stored bit for the block.

We now choose the points. Follow candidate $n$ by the fixed
reduction of $P$ to $F_{n+1}$. If the candidate works, the
composite matching must fix the spine. Indeed, $R(\zeros)=0$
and there are prescribed points $a_e\zeros$ of value one
arbitrarily close to $\zeros$, since $D$ is infinite. Thus $R$
is discontinuous at $\zeros$ relative to its domain.
Moving such a cylinder off the spine would compute this restriction
of $R$ from a fixed finite table. Hence the composite must also
fix every $a_e$. If the candidate tree map is invalid or the
composite moves the spine, we need no extra point for $n$.

Otherwise, for each $e$ we can select one of the two words
$a_e0^n b$, $b=0,1$, whose composite image has tail prefix
different from $0^{n+1}$. The two images are distinct, so such a
choice is computable in $e$ for this fixed $n$. Throughout the
selected image cylinder $F_{n+1}$ is zero.

At the selected word simulate the composite answer program on
its zero extension with final reply zero. This gives a partial
computable procedure in $e$. Since $D$ is noncomputable, there
is an $e$ on which it fails to return $D(e)$. Choose one. For
$b=0$ the zero extension is already $a_e\zeros$. For $b=1$ add
$a_e0^n1\zeros$ to the domain.

All choices agree because the answers are prescribed by $F_0$.
If candidate $n$ worked on the resulting domain, the simulated
reply zero would be the actual reply and the output would have
to be $D(e)$ on the selected input. Thus no candidate witnesses
$R\dil P$.
\end{proof}

We can also make the competing problem total and multivalued by
allowing both bits everywhere outside the prescribed domain.
In the finite lookup above, return any bit if the block is absent
from the list. The reductions still work, and the prescribed
points still defeat every candidate. For a total single-valued
test one must also commit to the answers at all other points.
The effective choice of depths in Theorem~\ref{thm:inf} achieves
this.

\subsection{When a single program gives every reduction}

Call $P$ a \emph{uniform lower bound} if one program takes $r$ to
a triple witnessing $P\dil F_r$. We still compare two such lower
bounds by ordinary diligent reducibility.

\begin{theorem}\label{thm:uniform}
The delayed test $A$ of \eqref{eq:delay} is greatest among uniform
lower bounds of \eqref{eq:chain}, even for partial multivalued
problems. Among uniform lower bounds in $\bd$ the greatest degree
is that of $\LPO$.
\end{theorem}
\begin{proof}
The witnesses for $A\dil F_r$ in Theorem~\ref{thm:shrink} are
uniform in $r$. At a block prefix allowing $a_e\zeros$, query
that point to obtain $D(e)$. Otherwise Lemma~\ref{lem:away}
computes the source table there. The spine reductions are
uniform by Proposition~\ref{prop:spine}.

Let $(\pi_r,J_r,H_r)$ be a uniform family witnessing $P\dil F_r$.
For each $r$ write $q_r=\widehat\pi_r^{-1}(\zeros)$. The prefixes
of $q_r$ are exactly the source words that $\pi_r$ sends to the
spine. We must choose one matching for $P\dil A$ even though
these paths may vary with $r$.

In both cases below we retain $\pi_0(w)$ whenever it is a spine
word. On such a word take the query $J_0(w,x)$, copy it through
its first one and write zeros thereafter. This operation is
computable also on $\zeros$, since each output bit depends only
on the input up to that position. It preserves the required
prefix. The value of $A$ on the new query is the value of $F_0$
on the old one, so we can pass the reply to $H_0$.

\smallskip
\noindent\textit{Two paths differ.}
Suppose $q_0\up k\ne q_j\up k$ for some $j,k$. Match by $\pi_0$.
For $|w|\ge k$, at least one of $\pi_0(w),\pi_j(w)$ contains a
one in its first $k$ bits, since $w$ cannot extend both initial
segments. Choose such an image. Its block index is less than $k$,
so the finitely many constants $D(0),\ldots,D(k-1)$ let us
evaluate the corresponding $F_0$ or $F_j$ on the query. At a
shorter word with $\pi_0(w)$ off the spine the same constants
suffice for $F_0$. In each simulation ask any question of $A$ in
$[\pi_0(w)]$, ignore the reply and use the computed bit in the
appropriate answer program. The existence of this reduction
allows us to fix $j,k$ and the constants once.

\smallskip
\noindent\textit{All paths agree.}
In the coordinates given by $\pi_0$, each $\pi_r\pi_0^{-1}$ fixes
the spine and every $a_e$. For $r\ge1$ let $\beta_{e,r}$ be the
unique word of length $r$ satisfying
\[
           \pi_r\pi_0^{-1}(a_e\beta_{e,r})=a_e0^r .
\]
These words need not be nested. We need a single computable tail
$z_e$ such that a prefix missing it also misses one of the
$[\beta_{e,r}]$. For each $r\ge1$ take bit $r-1$ of $z_e$ to
be the last bit of $\beta_{e,r}$. The uniform family of matchings
makes $z_e$ computable uniformly in $e$. If $\tau$ disagrees
with $z_e$ at position $r-1$, then $\tau$ is incompatible with
$\beta_{e,r}$. We can find such an $r$ by inspecting $\tau$
whenever it is not a prefix of $z_e$.

Apply $\pi_0$ and then add $z_e$ modulo two to the tail in each
block $e$. This gives a single computable tree automorphism.
Suppose $\pi_0(w)=a_e\tau$. If $\tau$ is a prefix of $z_e$,
the new image contains $a_e\zeros$. Querying $A$ there gives
$D(e)$, the reply required by $H_0$. Otherwise choose $r$ from a
disagreement. The cylinder $[\pi_r(w)]$ then misses $[a_e0^r]$,
so $F_r$ is zero throughout it. Ask any question of $A$ in the
new image cylinder and run $H_r$ with reply zero.

Each simulation uses an actual target reply on every valid input
of $P$. We have proved $P\dil A$ in both cases. Finally $\LPO$
is a uniform lower bound by the spine construction. Every uniform
lower bound in $\bd$ reduces to $A$ and hence is equivalent to
$\LPO$ by Corollary~\ref{cor:delayed}.
\end{proof}

\section{Further questions}\label{sec:questions}

The proof of Theorem~\ref{thm:dense} needs an effective way to
divide each block into cells before applying the cycle argument.
Every test in $\cl$ has finite tables, but the depths may have
no computable bound. Does every strict comparison in $\cl$ still
admit a strict intermediate in $\cl$?

Proposition~\ref{prop:anchor} gives a related question about
representation. For an anchored test with one positive cylinder
in each active block, the existence of a bounded representative
forces a computable depth bound on the test itself. For which
finite unions of cylinders does this implication hold?

\Needspace{9\baselineskip}
\appendix
\section{Comparing tables supplied after entry}\label{sec:conditional}

A reduction to a test with baseline tables can work in two ways
on a given input. It can predict the source bit correctly, or it
can ask a question whose answer reveals that the target differs
from its baseline. We describe the finite information needed to
make this choice. The criterion does not give a decision procedure
on program indices.

Let $f,g\in\cl$. For $g$ suppose we have a c.e.\ set $E$,
uniformly computable finite tables $B_e$, and a program that
supplies the true table of $g_e$ after $e$ enters $E$. For
$e\notin E$ we have $g_e=B_e$. As in Lemma~\ref{lem:baseline},
the baselines may be nonzero. Put
$S_e=\{x:g_e(x)\ne B_e(x)\}$. We also use finite tables whose
values are words of a given length.

At a source word $a_e\tau$ write the input as $a_e\tau x$.
The table $B'_{e,\tau}$ below predicts the answer from $x$.
The tables $L_{e,\tau,k}$ specify successive prefixes of the
query after the image of $\tau$. If the prediction is wrong,
each such prefix must still allow a tail in $S_e$.

\begin{proposition}\label{prop:conditional}
We have $f\dil g$ exactly when the following data exist.
\begin{enumerate}
\item A uniformly computable family $\rho_e$ of tree automorphisms
on tails.
\item A partial computable program giving the true finite table of
$f_e$ for each $e\in E$.
\item Uniformly computable finite Boolean tables $B'_{e,\tau}$ for
every $e$ and every tail word $\tau$. If $e\notin E$, then
$B'_{e,\tau}(x)=f_e(\tau x)$ for all $x$.
\item Uniformly computable finite tables $L_{e,\tau,k}$ with values
in $2^k$ for every $e,\tau,k$. For each $x$ the output at $k+1$
extends the output at $k$. For $e\in E$ and every $\tau,x,k$
we require
\[
 f_e(\tau x)\ne B'_{e,\tau}(x)
 \ \Longrightarrow\
 [\rho_e(\tau)L_{e,\tau,k}(x)]\cap S_e\ne\varnothing .
\]
\end{enumerate}
Given the codes for $f,g$ and the stated description of $g$, the
translations between these data and reduction witnesses are uniform.
\end{proposition}
\begin{proof}
A reduction fixes $a_e$, so its matching below $a_e$ gives
$\rho_e$. Once $e$ enters $E$, use the true table of $g_e$ to
answer the query at $a_e$ on any input $a_e x$. Apply
Lemma~\ref{lem:table} to the resulting computation of $f_e$.
This gives the source table in item~2.

At $w=a_e\tau$ on input $wx$, the query has the form
$a_e\rho_e(\tau)y(x)$. For each $k$, the function
$x\mapsto y(x)\up k$ is total and computable. Lemma~\ref{lem:table}
gives $L_{e,\tau,k}$. The outputs agree because they are prefixes
of the same query.

To obtain $B'_{e,\tau}$, simulate the answer program with the
baseline value at this query. Search for a finite table of the
simulation while watching for entry into $E$. If the search
finishes first, use its table. If entry comes first, use the true
source table from item~2 restricted to $[\tau]$. For $e\notin E$
the simulation is total and correct. If a prediction is wrong,
it must have come from the simulation, and the baseline reply
must differ from the actual reply. Hence $\rho_e(\tau)y(x)\in S_e$,
which gives every intersection in item~4.

Conversely, fix the spine and use $\rho_e$ in block $e$. Form
$y$ by taking the union of the compatible outputs $L_{e,\tau,k}(x)$
and query $a_e\rho_e(\tau)y$. If the reply differs from
$B_e(\rho_e(\tau)y)$, then $e\in E$ and item~2 supplies the
true source table. If the reply agrees, return $B'_{e,\tau}(x)$.
This is correct off $E$ by item~3. On $E$, an error would imply
by item~4 that every neighborhood of $\rho_e(\tau)y$ meets
$S_e$. The set $S_e$ is closed, being the disagreement set of
two finite tables. Thus $\rho_e(\tau)y$ itself would belong to
$S_e$, contrary to agreement with the baseline. Use
Proposition~\ref{prop:spine} on the spine.
\end{proof}

An anchor gives us a positive point in each active block. One
might try to choose the query by finding such a point in any
smaller cylinder that contains one. Call a total computable
function $q$ a \emph{sampler} if $q(e,\tau)\in[\tau]$ for all
$e,\tau$ and, on every active block, $q(e,\tau)\in U_e$ whenever
$[\tau]\cap U_e\ne\varnothing$.

\begin{example}
There is an anchored test with depth bound two and no sampler.
\end{example}
\begin{proof}
List the partial procedures $\Psi_n$ that output sequences. Give
every even block positive set $[0]$. For $e=2n+1$ wait for
$\Psi_n(e,1)$ to produce two bits of the form $1b$, where the
second argument is the one-letter word $1$. If it does, activate
the block with positive set $[0]\cup[1(1-b)]$.

Every active set contains $\zeros$ and is decided by two bits.
If $\Psi_n$ were a sampler, its output at $(2n+1,1)$ would have
to begin with $1b$ for some $b$. This activates the block. Its
positive part in $[1]$ is precisely the other child of $[1]$,
so the sampler misses it.
\end{proof}

\section{A membership bit and a path}\label{sec:mixed}

We now ask what information suffices to produce a reduction. Allow
all three programs in a witness to read the same binary sequence
$Z$, called an \emph{oracle}. For equivalence relations, Fokina,
Rossegger and San Mauro \cite[Definition~1.2 of the preprint]{FRS}
consider which oracles compute reductions in one direction or
in both. Here we keep the programs together with the oracle so
that we can ask for uniform conversions between witnesses.

Let $\mathcal R(f,g)$ be the set of sequences encoding three
program indices followed by the bits of $Z$, where the programs
with oracle $Z$ witness $f\dil g$. Use a fixed computable coding
from which we can recover the indices and the oracle. For
$\mathcal R_{\leftrightarrow}(f,g)$ encode two such triples,
one for each direction, followed by their common oracle. These
sets are mass problems. Two mass problems $P,Q$ are
\emph{Medvedev equivalent}, written $P\md Q$, if one algorithm
converts every member of $P$ into a member of $Q$ and another
does the reverse.

Let $T\subseteq\Tr$ be an infinite tree closed under prefixes
whose membership is decidable. A \emph{path} through $T$ is a
sequence all of whose prefixes lie in $T$. Write $[T]$ for the
set of paths. We use the following facts from the companion
paper \cite[Theorems~1.1 and~5.1]{Iso}. There are a fixed closed
set $U$ and a closed set $V$ obtained from an index for $T$,
both with empty interior, whose membership tests have ordinary
degree $\LPO$. A witness in either direction between the tests
computes a path through $T$. Conversely, a path used as oracle
gives witnesses in both directions. The conversions are uniform
in the index for $T$.

We also need both $U$ and $V$ to meet each first-bit cylinder.
In the construction in \cite[Section~3.2]{Iso}, each set has a
nonempty piece at each address $0^j10$. The addresses $10$
and $010$ give the required intersections.

Fix an infinite c.e.\ set $C$ and write $\chi_C$ for its sequence
of membership bits. Let $\langle p,q\rangle$ interleave the bits
of $p$ and $q$, starting with $p$. Put
$M=\{\langle\chi_C,p\rangle:p\in[T]\}$. We will place the path
problem on one branch and use the other to require $\chi_C$ in
just one direction.

\begin{theorem}\label{thm:mixed}
Define two tests by
\[
 \begin{array}{ll}
 f(0x)=\chi_U(x),& f(1x)=F^C_0(x),\\
 g(0x)=\chi_V(x),& g(1x)=\LPO(x).
 \end{array}
\]
Both tests have ordinary degree $\LPO$. Uniformly in the indices
for $C$ and $T$,
\[
  \mathcal R(f,g)\md\mathcal R_{\leftrightarrow}(f,g)\md M,
  \qquad
  \mathcal R(g,f)\md[T].
\]
\end{theorem}
\begin{proof}
For the ordinary upper reductions, read the first bit and use
the corresponding branch reduction to $\LPO$. Each right branch
gives the ordinary lower reduction by Proposition~\ref{prop:spine}.

We first show that any diligent witness, in either direction,
fixes the two first-bit branches. The source restrictions at
$00$ and $01$ are both discontinuous. Each contains a point of
the relevant closed set after removal of the first zero, and
empty interior guarantees points of its complement arbitrarily
close by. Swapping the first branches would send one of these
two cylinders to $[11]$, where the target is constant. Substituting
this constant would compute a discontinuous restriction. Even
with a fixed oracle, a computation returning a bit sees only
finitely many bits of the input, so this is impossible.

On the left, prepend zero to a word and its input before using
the witness. Remove the initial zero from the image word and
the query, and pass the reply to the original answer program.
This gives a witness between $\chi_U$ and $\chi_V$ in the
appropriate direction, from which we compute a path.

On the right, at every level only the cylinder along the zero
tail has a discontinuous restriction. The same continuity argument
fixes that cylinder and hence every block address in the branch.
For a forward witness run the answer program at $1a_e$ on
$1a_e\zeros$ with reply one. This is the actual reply of $\LPO$
on the matched block, so the output is $C(e)$. Thus a forward
witness, and in particular a joint witness, computes both
components of a member of $M$.

Conversely, use the path on the left to obtain both directions.
On the right use the identity matching and the computable spine
procedures. Inside a block we may query the input itself. In the
forward direction return $C(e)$ from the interleaved oracle.
In the reverse direction return one. Thus only the left branch
needs the path, and the reverse witness needs no bits of $\chi_C$. At the root read the first
bit and run the procedure for that branch, restoring the branch
bit on the query. The two branch matchings combine into one tree
automorphism in each direction. This gives forward and joint
witnesses from a member of $M$, and a reverse witness from a
path alone.
\end{proof}

\end{document}